\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Four Affine Diameters at a Minkowski Center and Five Near It},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 52A20, 52A35, 55M25},
  pdfkeywords={affine diameters, Minkowski center, convex bodies, Grünbaum conjecture, mod-2 degree}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\newenvironment{highlightbox}[1][]{\par\medskip\noindent\ignorespaces}{\par\medskip}

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\theoremstyle{plain}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\providecommand{\val}[1]{%
  \ifstrequal{#1}{bipyramidAntipodalPairs}{12}{%
  \ifstrequal{#1}{bipyramidAxialVerified}{5}{%
  \ifstrequal{#1}{bipyramidDiffFacets}{24}{%
  \ifstrequal{#1}{bipyramidEdgeEdgePairs}{6}{%
  \ifstrequal{#1}{bipyramidFacets}{6}{%
  \ifstrequal{#1}{bipyramidMeanN}{5}{%
  \ifstrequal{#1}{bipyramidOffAxisVerified}{33}{%
  \ifstrequal{#1}{bipyramidVertexFacetPairs}{6}{%
  \ifstrequal{#1}{simplexFiveDiameters}{31}{%
  \ifstrequal{#1}{simplexFourDiameters}{15}{%
  \ifstrequal{#1}{simplexThreeDiameters}{7}{%
  \ifstrequal{#1}{totalChecks}{85}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{bipyramidAntipodalPairs}{twelve}{%
  \ifstrequal{#1}{bipyramidAxialVerified}{five}{%
  \ifstrequal{#1}{bipyramidDiffFacets}{twenty-four}{%
  \ifstrequal{#1}{bipyramidEdgeEdgePairs}{six}{%
  \ifstrequal{#1}{bipyramidFacets}{six}{%
  \ifstrequal{#1}{bipyramidMeanN}{five}{%
  \ifstrequal{#1}{bipyramidOffAxisVerified}{thirty-three}{%
  \ifstrequal{#1}{bipyramidVertexFacetPairs}{six}{%
  \ifstrequal{#1}{simplexFiveDiameters}{thirty-one}{%
  \ifstrequal{#1}{simplexFourDiameters}{fifteen}{%
  \ifstrequal{#1}{simplexThreeDiameters}{seven}{%
  \ifstrequal{#1}{totalChecks}{eighty-five}{%
  \textbf{[MISSING WORD: #1]}}}}}}}}}}}}}%
}

\providecommand{\valtable}[1]{%
  \ifstrequal{#1}{bipyramidRows}{%
Minkowski center & $(0, 0, 0)$ & $3$ & $1$ & $4$ \\
Symmetry axis & $(0, 0, 1/10)$ & $3$ & $1$ & $4$ \\
Off-axis ($-x$) & $(-1/10, 0, 0)$ & $3$ & $2$ & $5$ \\
Off-axis ($+x$) & $(1/10, 0, 0)$ & $3$ & $2$ & $5$ \\
Off-axis ($+y$) & $(0, 1/10, 0)$ & $3$ & $2$ & $5$ \\
Generic interior & $(-1/10, 1/20, 1/30)$ & $3$ & $2$ & $5$ \\
  }{%
  \ifstrequal{#1}{simplexRows}{%
$2$ & $2$ & $3$ & $3$ & $3$ \\
$3$ & $3$ & $4$ & $7$ & $4$ \\
$4$ & $4$ & $5$ & $15$ & $5$ \\
$5$ & $5$ & $6$ & $31$ & $6$ \\
  }{%
  \textbf{[MISSING TABLE: #1]}}}%
}

\title[Affine Diameters Near Centers]{Four Affine Diameters at a Minkowski Center and Five Near It}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 28, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $2$ of $2$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif}, and \url{https://mathdiscoveries.org/results/grunbaum-affine-diameters-conjecture}. The statement audit is an automated check only.}

\begin{document}

\begin{abstract}
Gr\"{u}nbaum asked whether every convex body in $\mathbb{R}^d$ ($d\ge2$) has an interior point on at least $d+1$ affine diameters, chords joining opposite parallel supports. We prove two bounds for every compact convex body $K \subset \mathbb{R}^d$ ($d \ge 3$) with nonempty interior. Every Minkowski center $p$ of $K$ lies in $\operatorname{int} K$ and on at least $4$ distinct affine diameters. This settles the question for $d=3$. Every open neighborhood of any Minkowski center contains an interior point $q$ on at least $5$ distinct affine diameters. This gives the required point for $d=4$. A center minimizes the scale $r \ge 1$ for which $K-p \subseteq -r(K-p)$. A mountain pass for the radial ratio supplies the fourth chord. A local bound of four would give four inverse branches over zero for a map of odd mod-$2$ degree. The proof needs no boundary regularity and leaves $d\ge5$ undecided. Pure-kernel Lean~4 verifies all six stated results, including both bounds. Companion page and archive: \url{https://mathdiscoveries.org/results/grunbaum-affine-diameters-conjecture}.
\end{abstract}

\maketitle

\section{Affine diameters at and near a center}

A convex body $K\subset\mathbb R^d$ is compact and convex with nonempty interior. Count a chord $[w,x]$ once, regardless of orientation, if its endpoints lie on opposite parallel supports. Equivalently, for some unit $n$,
\begin{equation}\label{eq:aff-diam}
 n\cdot w\le n\cdot v\le n\cdot x\quad(v\in K),\qquad
 n\cdot w<n\cdot x.
\end{equation}
Write $N(q)$ for the number, possibly infinite, of these \emph{affine diameters} through $q$. Multiple supporting normals give no extra count.

Gr\"{u}nbaum's question~\cite{grunbaum1963} asks whether $N(q)\ge d+1$ somewhere in the interior for $d\ge2$ (see~\cite{soltan2005}, Problem~6.2, \cite{karasev2011}, Remark~2.5, and~\cite{guo2018}). We look near the points where the body is easiest to cover by a dilated reflection. A \emph{Minkowski center} is any $p\in K$ attaining the minimum $r$ of $s$ over $q\in K$, $s\ge1$ subject to
\begin{equation}\label{eq:minkowski-ratio}
 K-q\subseteq -s(K-q).
\end{equation}
Klee's critical set consists of these centers. At each, at least $r+1$ chords have the extreme ratio $r$~\cite{klee1953}, as reported in~\cite{soltan2005}, Section~5. This gives three affine diameters for $d\ge2$ (Result~5.3), and enough for Gr\"{u}nbaum when $r>d-1$ (see also~\cite{guo2018}, abstract).

A triangle attains three in the plane. In higher dimensions a fourth diameter passes through the center, but a fifth need only come close. The bipyramid in Section~\ref{sec:witnesses} has just four at its unique center.

\begin{proposition}[Existence of a Minkowski center]\label{prop:minkowski-center}
  For every integer $d \ge 0$ and every compact convex body $K \subset \mathbb{R}^d$ with nonempty interior, there exists a Minkowski center $p \in K$.
\end{proposition}

\begin{highlightbox}
\begin{theorem}[Four affine diameters at every Minkowski center]\label{thm:theoremA}
  For every integer $d \ge 3$, every compact convex body $K \subset \mathbb{R}^d$ with nonempty interior, and every Minkowski center $p$ of $K$, we have $p \in \operatorname{int} K$ and $N(p) \ge 4$.
\end{theorem}
\end{highlightbox}

\begin{corollary}[Gr\"{u}nbaum's conjecture in dimension three]\label{cor:grunbaum3}
  Every compact convex body $K \subset \mathbb{R}^3$ with nonempty interior admits an interior point $p \in \operatorname{int} K$ lying on at least $4$ distinct affine diameters.
\end{corollary}

\begin{highlightbox}
\begin{theorem}[Five affine diameters near every Minkowski center]\label{thm:theoremB-local}
  For every integer $d \ge 3$, every compact convex body $K \subset \mathbb{R}^d$ with nonempty interior, every Minkowski center $p$ of $K$, and every open neighborhood $U \subset \mathbb{R}^d$ of $p$, there exists $q \in U \cap \operatorname{int} K$ with $N(q) \ge 5$.
\end{theorem}
\end{highlightbox}

\begin{theorem}[Global five-diameter bound]\label{thm:theoremB}
  For every integer $d \ge 3$ and every compact convex body $K \subset \mathbb{R}^d$ with nonempty interior, there exists $q \in \operatorname{int} K$ with $N(q) \ge 5$.
\end{theorem}

\begin{corollary}[Gr\"{u}nbaum's conjecture in dimension four]\label{cor:grunbaum4}
  Every compact convex body $K \subset \mathbb{R}^4$ with nonempty interior admits an interior point $q \in \operatorname{int} K$ lying on at least $5$ distinct affine diameters.
\end{corollary}

First, we join two maximizing directions on the sphere. A mountain pass between them gives a fourth diameter.

Second, we suppose four is a local upper bound. Moving the base point preserves each diameter in a separate direction patch, giving four local inverses.

Finally, we count modulo two. The four local inverses contribute zero and the disk bundle boundary contributes one (Figure~\ref{fig:proof-arch}). Box~1 compares a center and a nearby point using \texttt{compute.py}.

\begin{paperbox}[H]
\vspace{2pt}
{\noindent\centering\footnotesize\bfseries Box 1: Instant pure-stdlib finite-witness replay (\texttt{compute.py})\par}
\vspace{2pt}
\begin{Verbatim}[
  fontsize=\footnotesize,
  frame=lines,
  framesep=6pt,
  framerule=0.5pt
]
def box1_bipyramid_witness():
    verts = [
        (Fraction(2), Fraction(0), Fraction(0)),
        (Fraction(-1), Fraction(2), Fraction(0)),
        (Fraction(-1), Fraction(-2), Fraction(0)),
        (Fraction(0), Fraction(0), Fraction(1)),
        (Fraction(0), Fraction(0), Fraction(-1)),
    ]
    _, pairs = _antipodal_pairs_3d(verts)
    center = (Fraction(0), Fraction(0), Fraction(0))
    nearby = (Fraction(-1, 10), Fraction(0), Fraction(0))
    n_center = len(_count_diameters_3d(verts, pairs, center))
    n_nearby = len(_count_diameters_3d(verts, pairs, nearby))
    assert n_center == 4 and n_nearby == 5
    return n_center, n_nearby
\end{Verbatim}
\end{paperbox}

\begin{figure}[t]
  \centering
  \includegraphics[width=0.98\linewidth]{figures/proof_architecture.png}
  \caption{The six results. Persistence connects the pass argument to the count modulo two.}
  \label{fig:proof-arch}
\end{figure}

\section{A fourth diameter by a mountain pass}\label{sec:part1}

\subsection*{Step 1. Chords of maximal length}

For a convex body $C$, $h_C(n)=\max_{v\in C}n\cdot v$ is Lipschitz with constant $\max_{v\in C}|v|$. For $y\notin C$ choose $x$ nearest in $C$. Differentiating $|y-x-t(v-x)|^2$ at $t=0$ from the right gives $(y-x)\cdot(v-x)\le0$ for $v\in C$. Thus $y-x$ strictly separates $y$ from $C$, so support inequalities characterize inclusion. Limits of unit separators along an exterior sequence give a support at every boundary point.

For $q\in\operatorname{int} K$ and $u\in S^{d-1}$ the exit length
$\rho_q(u)=\max\{t\ge0:q+tu\in K\}$ is positive and jointly continuous. For $(q_j,u_j)\to(q,u)$ these lengths are bounded by $\operatorname{diam}K$. Closedness bounds each subsequential limit above by $\rho_q(u)$. For $0\le t<\rho_q(u)$, interpolating an interior ball about $q$ with the exit point shows $q+tu$ is interior, so $q_j+tu_j\in K$ eventually.

The exit length $L(u)$ of $K-K$ from $0$ is the longest chord length parallel to $u$. A unit support normal $n$ at $x-w=L(u)u$ gives $n\cdot(x-w)=h_K(n)+h_K(-n)>0$, hence opposite supports at $x,w$. Conversely \eqref{eq:aff-diam} gives this equality, so $x-w$ is the boundary point on its ray. Thus $u$ gives an affine diameter through $q$ exactly when $\rho_q(u)+\rho_q(-u)=L(u)$. Diameters through $q$ correspond to unoriented directions, with incidence closed in $\operatorname{int}K\times\mathbb R P^{d-1}$.

\subsection*{Step 2. Centers and their maximizing rays}

\begin{proof}[Proof of Proposition~\ref{prop:minkowski-center}]
Take concentric closed balls of radii $0<b\le B$ about an interior point, one inside $K$ and one containing $K$. Their center is feasible with $s=B/b$. Feasibility is closed since it requires $q-(x-q)/s\in K$ for every $x\in K$. Minimize on the resulting nonempty compact subset of $K\times[1,B/b]$.
\end{proof}

Every center $p$ is interior. Otherwise reflecting an interior point $x$ to $p-(x-p)/r$ crosses a support at $p$. In dimension zero the only point is interior. Henceforth take $d\ge2$. Write $R_q(u)=\rho_q(u)/\rho_q(-u)$. Then $f_q=\log R_q$ is continuous and odd.

Translate $p$ to $0$. Testing \eqref{eq:minkowski-ratio} on rays gives $r=\max R_0$ by reciprocity. At a maximizer the exits are $x=\rho_0(u)u$ and $-x/r$. A support at $-x/r$ bounds all $-v/r$ for $v\in K$, so its opposite supports $K$ at $x$. If $r=1$ every direction works. For $r>1$ distinct maximizers give distinct diameters.

Suppose $r>1$ with finitely many maximizing exits $x_1,\ldots,x_m$. Write $v=\sum_i x_i$, $h=h_K$ and $g(n)=h(n)-rh(-n)\le0$. If $g(n)=0$, a point attaining $h(n)$ reflects to the opposite support, so is some $x_i$. The others project to at least $-h(n)/r$, giving $n\cdot v\ge h(n)(1-(m-1)/r)$.

If $m<r+1$, this is positive. Moving the center to $tv$ changes $g$ to $g(n)-(1+r)t\,n\cdot v$, negative wherever $n\cdot v>0$ for $t>0$. On the compact complement $g$ is uniformly negative, so small $t$ works there too. Taking $tv$ interior, the maximum of $h_{K-tv}(n)/h_{K-tv}(-n)$ is then below $r$ and at least $1$ by reciprocity. Step~1 makes it feasible, a contradiction. Thus $m\ge r+1$, in particular $m\ge3$.

\begin{remark}[Klee's bound]\label{rem:step2}
This proves the bound reported in~\cite{soltan2005} without using Klee's original proof, which we have not read. Simplices attain equality (Section~\ref{sec:witnesses}).
\end{remark}

\subsection*{Step 3. A shift that raises the ratio}

Translate an arbitrary interior $q$ to $0$. Suppose the chord through $0$ in direction $u$ falls short of a longest parallel chord $[w,x]$, where $x-w=Lu$ and $L=L(u)$. The same shift $x$ works for every unit $y$ near $u$ and every sufficiently small $t>0$. We claim
\begin{equation}\label{eq:improving-shift}
 f_0\bigl((y+tx)/|y+tx|\bigr)> f_0(y).
\end{equation}
Indeed the gauge $P(y)=\inf\{s>0:y\in sK\}$ is positively homogeneous and subadditive by convexity. An interior ball of radius $b$ at $0$ gives $P(\pm y)\le |y|/b$, hence continuity. For $y\ne0$, $P(y)=|y|/\rho_0(y/|y|)$, so the radial ratio is $P(-y)/P(y)$.

Now $P(y+tx)\le P(y)+t$ and $P(-y-tx)\ge(1+tL)P(-y)-t-tL P(u-y)$ by applying subadditivity to $-(1+tL)y=(-y-tx)+tw+tL(u-y)$ and using $P(w)\le1$. Thus $P(y)P(-y-tx)-P(-y)P(y+tx)$ is at least $t$ times
\[
 LP(y)P(-y)-P(y)-P(-y)-LP(y)P(u-y).
\]
At $u$ this equals $(L-\rho_0(u)-\rho_0(-u))/(\rho_0(u)\rho_0(-u))>0$. The strict sign persists on a neighborhood. Taking $t|x|<1$ keeps both denominators positive, proving \eqref{eq:improving-shift}. In particular every local maximum of $f_q$ yields an affine diameter.

\subsection*{Step 4. The intervening level}

For fixed distinct $a,b\in S^{d-1}$ let
\begin{equation}\label{eq:minimax}
 c(q)=\sup_{\gamma:a\to b}\min_{t\in[0,1]}f_q(\gamma(t)),
\end{equation}
over continuous paths on the sphere. Each minimum, hence the supremum, varies by at most $\|f_q-f_{q'}\|_\infty$ when $q$ changes to $q'$. Write $c=c(q)$ and $f=f_q$. If $c<\min(f(a),f(b))$, some direction at level $c$ gives an affine diameter.

Otherwise cover the compact level by finitely many open balls whose closures avoid $a,b$ and lie in neighborhoods from Step~3. For a ball of center $u$ and radius $\tau$ take its shift $x$ with $\varphi(y)=\kappa\max(0,\tau-|y-u|)$ for small $\kappa>0$. Normalizing $y+\varphi(y)x$ continuously raises $f$ inside and fixes the complement. The composition $T$ never decreases $f$. A point at level $c$ stays fixed until the first ball containing it, so $f\circ T>c$ on $\{f\ge c\}$. By compactness of $\{f\circ T\le c\}$ this holds on $\{f\ge c-\varepsilon\}$ for some $\varepsilon>0$. Applying $T$ to a path with minimum above $c-\varepsilon$ preserves the endpoints and gives minimum above $c$, impossible.

\begin{proof}[Proof of Theorem~\ref{thm:theoremA} and Corollary~\ref{cor:grunbaum3}]
Step~2 settles the infinite case. Otherwise $r>1$ and the $m\ge3$ maximizing directions $u_i$ have value $M=\log r$. Only their antipodes have value $-M$. Take $a=u_1$, $b=u_2$. Since $d\ge3$, we can join them avoiding the minima. Stereographic projection from one minimum leaves $\mathbb R^{d-1}$ minus finitely many points. Join the endpoints by two segments via a point off every line through an endpoint and a deleted point. Compactness of the path gives $c(p)>-M$.

Every path crosses the boundary of a small closed cap about $a$ omitting all other maxima. There $f_p$ has maximum strictly below $M$, so $c(p)<M$. Step~4 gives an affine diameter at this intermediate level. Neither orientation of any maximizing line has that value. Thus $N(p)\ge m+1\ge4$, and Proposition~\ref{prop:minkowski-center} gives the result for $d=3$.
\end{proof}

\begin{remark}\label{rem:dimension}
Avoiding the minima is the only step requiring $d\ge3$. On the circle they can separate the maxima.
\end{remark}

\section{Why four cannot persist alone}\label{sec:part2}

Take $d\ge3$ and translate a Minkowski center to $0$. Suppose some open ball $U$ about $0$ in $\operatorname{int}K$ satisfies
\begin{equation}\label{eq:local-cap}
 N(q)\le4 \qquad(q\in U).
\end{equation}
Represent $X=\mathbb R P^{d-1}$ by the rank-one projections $\pi_\ell=uu^{\mathsf T}$ for unit $u\in\ell$. This is a compact metric space. Near $\mathbb R u_0$, normalizing $\pi_\ell u_0$ chooses $u$ continuously. Put $Q_\ell=I-\pi_\ell$. Call a diameter direction through $0$ a root.

\subsection*{Step 5. Persistence of all four directions}

Steps~2--4 give $4\ge N(0)\ge m+1\ge4$. Thus the roots are the lines $\ell_i$ of three maximizers $u_i$, $1\le i\le3$, and a fourth line $\ell_4$ at the pass level $c(0)$ for $a=u_1$, $b=u_2$. Fix any disjoint open neighborhoods $W_i$ of the four roots. Near $0$ each $q$ has exactly one diameter direction in each $W_i$. Here is why.

For the maxima we use the persistence argument of Soltan and Nguy\^{e}n~\cite{soltan1988} as reproduced in~\cite{soltan2005}, Result~6.3. Take small closed caps about the $u_i$ projecting into $W_i$. Write $D<M$ for the largest boundary value of $f_0$ on these caps, and put
$\eta=(M-\max\{D,|c(0)|\})/4$.
Joint continuity on a small closed ball times the sphere gives $\|f_q-f_0\|_\infty<\eta$ for $q$ near $0$. On each cap $f_q(u_i)>M-\eta$ but all boundary values are at most $D+\eta<M-\eta$. The interior maximum gives a diameter by Step~3.

For the same fixed endpoints, $|c(q)|\le|c(0)|+\eta\le M-3\eta$. Step~4 therefore gives a diameter distinct from the three just found, even after reversing orientations. Its direction must lie in $W_4$ for $q$ sufficiently near $0$. Otherwise take $q_j\to0$ with pass directions outside $W_4$ and extract converging unit representatives at level $c(q_j)$. Closed incidence gives a root outside $W_4$ at level $c(0)$, impossible since the first three lines have levels $\pm M$. Now \eqref{eq:local-cap} gives uniqueness. We may repeat this argument after any shrinking of the $W_i$.

\subsection*{Step 6. When parallel chords coexist}

For $\ell=\mathbb R u$, $|u|=1$, write $z=L(u)u$ and $D(\ell)=\{a:a+z/2,\ a-z/2\in K\}$. The sign of $u$ does not affect $D(\ell)$. Each set is nonempty, compact and convex in $K$. Local choice of $u$ and continuity of $L$ give a closed graph. Step~1 lists all affine diameters parallel to $\ell$ as $[a-z/2,a+z/2]$. For interior $q$,
\begin{equation}\label{eq:perp-incidence}
 q\in[a-z/2,a+z/2]\quad\Longleftrightarrow\quad Q_\ell q=Q_\ell a,
\end{equation}
since the two supports bound the entire line section in $K$.

Suppose $x=a+z/2$, $w=a-z/2$ and $q_0=\lambda x+(1-\lambda)w\in U$, $0<\lambda<1$. If $a+h$ is a second midpoint, a support normal $n$ at $z$ in $K-K$ puts $x,x+h$ on one support and $w,w+h$ on the opposite one. In particular $n\cdot h=0<n\cdot z$. Choose $0<t<1$ with $q_0+th\in U$. For $|s|<\min(t,1-t)$ let
\[
 x_s=x+(t+(1-\lambda)s)h,\qquad w_s=w+(t-\lambda s)h.
\]
Both coefficients lie in $(0,1)$, so the endpoints stay on their support faces. The same weighted average gives $q_0+th$ for every $s$, while $x_s-w_s=z+sh$. Two such vectors can be parallel only if equal, by applying $n$. This gives a continuum of diameters through one point of $U$, contradicting \eqref{eq:local-cap}.

Thus $D(\ell_i)=\{a_i\}$. Choose signs continuously near $\ell_i$ and write $0=a_i+\mu_i z(\ell_i)$, $|\mu_i|<1/2$. For $\ell\to\ell_i$ every choice $a\in D(\ell)$ tends to $a_i$ by compactness and closed graph. Hence $a+\mu_i z(\ell)$ lies in $U$ for all sufficiently close lines. The preceding argument gives disjoint open neighborhoods $V_i$ on which $D(\ell)=\{a(\ell)\}$. The same compactness argument makes $a$ continuous on $V=\bigcup_i V_i$.

\subsection*{Step 7. From chords to local inverses}

Choose $W_i$ with $\overline W_i\subset V_i$, set $W=\bigcup_i W_i$ and choose a continuous cutoff $\alpha$ equal to one on $\overline W$ with support in $V$ (truncate $1-C\operatorname{dist}(\ell,\overline W)$ at zero for large $C$). Extend $\alpha a$ by zero. Cover $X$ by finitely many balls of radius $1/k$ about $e_j$, pick $a_j\in D(e_j)$ and normalize the functions $\max(0,1/k-\operatorname{dist}(\ell,e_j))$ to sum to one as $\varphi_j$. Put
\[
 A_k=\alpha a+(1-\alpha)\sum_j\varphi_j a_j,\qquad
 s_k(\ell)=Q_\ell A_k(\ell).
\]
On $W$ the zeros of $s_k$ are exactly the roots by \eqref{eq:perp-incidence}. If extraneous zeros persist along a subsequence $k\to\infty$, take $\ell_k\to\ell_*\notin W$ at those zeros with $A_k(\ell_k)\to a_*\in K$. Every term of positive weight comes from a line within $1/k$ of $\ell_k$. By compactness and closed graph all such terms eventually lie in $D(\ell_*)+B_\varepsilon(0)$ for each $\varepsilon>0$. Convexity puts their average there too. Thus $a_*\in D(\ell_*)$ and $Q_{\ell_*}a_*=0$, an excluded root. Fix $s=s_k$ for large $k$.

On the tautological unit disk bundle define
\begin{equation}\label{eq:bundle-map}
 \begin{aligned}
 T&=\{(\ell,y):\ell\in X,\ y\in\ell,\ |y|\le1\},\\
 \Phi(\ell,y)&=y+\min(1,2-2|y|)\,s(\ell).
 \end{aligned}
\end{equation}
This compact space has local coordinates $\ell=\mathbb R(u_0+v)$ for $v$ near zero in $u_0^\perp$ and $y=t u(\ell)$, $|t|\le1$. Its boundary $|y|=1$ maps homeomorphically to $S^{d-1}$ with inverse $y\mapsto(\mathbb R y,y)$. Orthogonality gives exactly four zeros $x_i=(\ell_i,0)$.

Each zero has a neighborhood mapped homeomorphically onto a ball. Indeed choose compact neighborhoods $C_i\subset W_i$ of $\ell_i$ and restrict to $K_i=\{(\ell,y)\in T:\ell\in C_i,\ |y|\le1/2\}$. Choose $0<\varepsilon<1/2$ below the positive minimum of $|\Phi|$ outside the interiors of these sets, small enough for Step~5 with $\operatorname{int} C_i$ on $\overline B_\varepsilon(0)\subset U$. For $v$ in that ball the equation $\Phi(\ell,y)=v$ in $K_i$ reads $y=\pi_\ell v$, $Q_\ell a(\ell)=Q_\ell v$. By \eqref{eq:perp-incidence} and Step~5 exactly one line in $C_i$ works, and $|\pi_\ell v|\le\varepsilon$. Thus $K_i\cap\Phi^{-1}(\overline B_\varepsilon(0))$ maps continuously and bijectively onto this closed ball. Compactness makes the inverse continuous. Restricting to the open ball gives the required disjoint open neighborhoods $O_i$.

\subsection*{Step 8. Local classes modulo two}

We give the chain argument to specify precisely what is counted. Use singular chains over $\mathbb F_2$, finite sums of maps of ordered simplices into $Y$. The ordered faces give $\partial$, with $\partial^2=0$ by pairwise cancellation. Take cycles modulo boundaries, quotienting chains by those in $A$ for $H_n(Y,A)$, and augment degree zero by the coefficient sum for reduced homology. Taking boundaries gives a natural map $H_n(Y,A)\to\widetilde H_{n-1}(A)$ for $n\ge1$.

The prism over $[v_0,\ldots,v_n]$ has simplices
$[v_0^0,\ldots,v_i^0,v_i^1,\ldots,v_n^1]$ for $0\le i\le n$, where $v^t=(v,t)$. Interior faces cancel, giving $\partial P+P\partial=f_{0\#}+f_{1\#}$ for any homotopy of pairs. Thus contractible spaces have zero reduced homology. For contractible $Y$ and nonempty $A$ the boundary map above is an isomorphism. Every reduced cycle in $A$ bounds in $Y$, and if $\partial c=\partial b$ with $b$ in $A$, then $c+b$ bounds in $Y$.

For any open cover we may use only simplices lying in single members. Indeed barycentric subdivision $S$ cones the subdivided boundary to the barycenter. It shrinks domain mesh by a factor at most $n/(n+1)$ since each new edge joins barycenters of nested faces. The Lebesgue number of the pulled-back cover on each simplex thus suffices for any finite chain. Subdivision is chain homotopic to the identity within each simplex. Inductively cone the cycle $\iota+S\iota+H\partial\iota$ of the identity simplex to its barycenter, starting with $H=0$ on vertices. This gives $\partial H+H\partial=1+S$ after composition with any simplex. Hence subdivision gives small representatives of relative classes. If a small cycle bounds relatively, subdivide the filling too. The homotopy on the original cycle stays small and respects $A$, proving injectivity.

For finitely many points $Z=\{z_i\}$ of a metric space with disjoint open neighborhoods $O_i$, use the cover by those sets and $Y\setminus Z$. Modulo simplices avoiding $Z$, each remaining small simplex belongs to exactly one $O_i$. This splits the relative complex and gives excision
\begin{equation}\label{eq:excision}
 \bigoplus_i H_n(O_i,O_i\setminus\{z_i\})\simeq H_n(Y,Y\setminus Z).
\end{equation}
Forgetting all but $z_i$ projects to its summand.

The ordered facet sum of an $n$-simplex $\Delta$ generates $\widetilde H_{n-1}(\partial\Delta)\cong\mathbb F_2$. For $n=1$ this is the sum of two points. Otherwise take a facet $F$ opposite $v$, with barycenter $b$. Cover $\partial\Delta$ by deleting $v$ and $b$ respectively. The first open set retracts along rays from $v$ onto $F$. The second retracts by pushing $F\setminus\{b\}$ onto $\partial F$ to the cone on $\partial F$ with apex $v$. Both are contractible. On the intersection follow the second push by sliding down the punctured cone to $\partial F$.

Splitting a small cycle as $a_1+a_2$ in the two sets sends its class to $[\partial a_1]=[\partial a_2]$ on the intersection, in reduced homology one degree lower. A different split changes the common boundary by a boundary there, and splitting a small filling shows boundaries map to zero. Every reduced cycle on the intersection bounds on each side, giving surjectivity by adding the fillings. If $\partial a_1=\partial e$ on the intersection, both $a_i+e$ bound on their respective sides, giving injectivity. The facet sum splits as $F$ and the remaining facets, mapping to $\partial F$, the generator by induction.

For $a$ interior to $\Delta$, radial retraction from $a$ and the boundary isomorphism now make the identity simplex a generator of $H_n(\Delta,\Delta\setminus\{a\})\cong\mathbb F_2$. Excision transfers this to any embedded closed simplex with open interior, in particular to local homology in $\mathbb R^n$.

\subsection*{Step 9. The boundary and the four zeros}

Order each facet of $P=\{u:\sum_j|u_j|=1\}$ by coordinate index on the vertices $\pm e_j$. Sum the prism simplices over these facets, mapping $P\times[0,1]$ to $T$ by $(u,t)\mapsto(\mathbb R u,t u/|u|)$. For $t>0$ the inverse is $u=y/\sum_j|y_j|$, $t=|y|$. At zero exactly antipodal pairs are identified. In the resulting chain $C$, interior prism faces cancel, as do adjacent side faces by their common ordering. Opposite bottom facets give identical singular simplices in that order, so they cancel too. Only the top facets remain. Thus $\mu=[C]\in H_d(T,\partial T)$ and $[\partial C]\ne0$, detected at an interior point of a single top facet by Step~8.

Likewise $\mu$ restricts to a generator at each open prism simplex point. Such points are dense up to the zero section by taking $t\downarrow0$. To reach any interior $x$ take a chart centered there containing a closed ball of radius $R$. Choose $|v|<R/2$ in the dense set and use the isotopy $z\mapsto z+\tau\max(0,1-|z|/R)v$, $0\le\tau\le1$. The perturbation has Lipschitz constant less than one, so solving for the inverse is a contraction with continuous dependence on the image. Extend by the identity outside the ball. This fixes $\partial T$ and carries $x$ to $v$. Homotopy invariance fixes $\mu$, hence naturality gives the local generator also at $x$.

\begin{proof}[Proof of Theorems~\ref{thm:theoremB-local}--\ref{thm:theoremB} and Corollary~\ref{cor:grunbaum4}]
Assume \eqref{eq:local-cap}. The class $\Phi_*\mu$ lies in the local homology group $H_d(\mathbb R^d,\mathbb R^d\setminus\{0\})\cong\mathbb F_2$ and has nonzero boundary. Indeed $\partial T$ maps homeomorphically to the sphere, which is a deformation retract of punctured space, and $[\partial C]\ne0$. Hence $\Phi_*\mu=1$.

But the map factors on relative homology through $H_d(T,T\setminus\{x_1,\ldots,x_4\})$. By \eqref{eq:excision} the image of $\mu$ there has four generator components. Each maps to one by the homeomorphism $O_i\to B_\varepsilon(0)$ of Step~7 and excision at the origin. Thus
\begin{equation}\label{eq:parity-contradiction}
 1=\Phi_*\mu=1+1+1+1=0\quad\text{in }\mathbb F_2.
\end{equation}
Every open neighborhood of the interior center contains a ball as above, on which the cap is therefore impossible. Taking a center from Proposition~\ref{prop:minkowski-center} and the whole space as neighborhood gives the global bound. Specializing to $d=4$ proves the corollary.
\end{proof}

\section{Two exact counts}\label{sec:witnesses}

The \val{totalChecks} rational checks in \texttt{compute.py} illustrate the proof. The six Lean statements concern the general bounds, without a sharpness claim for these examples.

\paragraph{Simplex.}
In barycentric coordinates on $\Delta_d=\operatorname{conv}\{0,e_1,\ldots,e_d\}$, feasibility of $(b,s)$ at vertex $i$ requires $(s+1)b_i\ge1$. Summing gives $s\ge d$, with equality only at the barycenter $p$. There reflection at scale $d$ sends coordinates $a_i$ to $(1-a_i)/d$. It lands on the boundary precisely for vertices, so $r=d$ and the number of maximizing rays is $m=d+1$.

Opposite supports use disjoint vertex sets. Since $p$ has positive equal coordinates, a chord through $p$ must use all vertices with uniform weights on each side. Conversely, summing coordinates over either part of a nontrivial split exposes the two faces. Unordered splits give $2^d-1$ chords, hence \val{simplexThreeDiameters}, \val{simplexFourDiameters} and \val{simplexFiveDiameters} in dimensions three through five (Table~\ref{tab:simplices}).

\paragraph{Triangular bipyramid.}
Let $P$ have equatorial vertices $v_0=(2,0,0)$, $v_1=(-1,2,0)$, $v_2=(-1,-2,0)$ and poles $\pm e_3$. This is Soltan's example~\cite{soltan2005} (p.~54) in dimension three up to a linear change of coordinates. Projection onto the triangle gives $r\ge2$ and forces any center at equality onto the axis. From height $z$, reflecting $v_0$ gives $(-1,0,3z/2)$. The inequalities $-x\pm z\le1$ for $P$ force $z=0$. At the origin reflection by $-1/2$ sends each pole strictly inside and each $v_i$ to the opposite edge midpoint. This proves feasibility by convexity. No two such midpoints share a facet, so only the three vertex rays maximize.

\begin{figure}[!htbp]
  \centering
  \includegraphics[width=0.96\linewidth]{figures/bipyramid_bifurcation.png}
  \caption{A and B show the equatorial medians and the eight red probes with five diameters near the center $p$ with four. C plots $f_0$ at $(\cos\theta,0,\sin\theta)$. The diamonds mark the two orientations of the vertical chord at the pass level zero.}
  \label{fig:bipyramid}
\end{figure}

The \val{bipyramidFacets}-facet body has \val{bipyramidDiffFacets} difference-body facets. Their normals exhaust the maximal opposite face pairs by Step~1. Up to reversal these are \val{bipyramidVertexFacetPairs} vertex--facet (VF) and \val{bipyramidEdgeEdgePairs} slant-edge pairs (EE). In each of the \val{bipyramidAntipodalPairs} tetrahedra spanned by a pair, solve for nonnegative barycentric weights of $q$, normalize on each side and deduplicate unordered endpoint pairs. The tetrahedron volumes sum to $\val{bipyramidMeanN}$ times the volume of $P$ by determinants. This gives the mean count~\cite{barany2016} since duplicates occur only on tetrahedron boundaries.

\begin{table}[!htb]\papertablefit{1}
\begin{minipage}[t]{0.38\linewidth}
  \centering
  \caption{Simplices.}
  \label{tab:simplices}
  \begin{tabular}{@{}rrrrr@{}}
    \toprule
    $d$ & $r$ & $m$ & $N(p)$ & $d+1$ \\
    \midrule
    \valtable{simplexRows}
    \bottomrule
  \end{tabular}
\end{minipage}\hfill
\begin{minipage}[t]{0.60\linewidth}
  \centering
  \caption{Bipyramid chords.}
  \label{tab:bipyramid}
  \begin{tabular}{@{}llrrr@{}}
    \toprule
    Locus & Point $q$ & VF & EE & $N(q)$ \\
    \midrule
    \valtable{bipyramidRows}
    \bottomrule
  \end{tabular}
\end{minipage}
\end{table}

At $p=0$ only the three medians and the vertical chord occur. The latter realizes the pass at level zero (Figure~\ref{fig:bipyramid}). It is the sole edge chord at all \val{bipyramidAxialVerified} axial probes. At height $1/10$ the chord from $v_0$ ends at $(-6/7,0,1/7)$. Each of the \val{bipyramidOffAxisVerified} off-axis probes, including $(-1/4,0,0)$ and the eight plotted points, gives two edge chords and three vertex--facet chords. So does the additional generic point in Table~\ref{tab:bipyramid}.

\FloatBarrier

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
The Lean proofs listed below were checked in Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Grunbaum\allowbreak{}Affine\allowbreak{}Diameters\allowbreak{}Conjecture} ($287$ public declarations axiom-checked in the sealed snapshot; $28$ declarations listed in \texttt{Verify.lean}) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $2$ of $2$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $4$ of $4$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $6$ of $6$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Verification status:} Independent kernel replay: sealed. Statement audit: 6/6 exact (automated check only). Witnesses (GrunbaumAffineDiametersConjecture/axioms.out): 6 of 6 binder-inhabitation checks checked by the kernel build.
\item \textbf{Public Repository:} The paper's public repository holds the Lean~4 definitions and theorem signatures ($9$ definitions, $6$ theorem signatures), $6$ of $6$ binder-inhabitation checks checked by the kernel build, the recorded axiom output (\texttt{axioms.out}), the statement audit (\texttt{fidelity.json}), and the check receipt with per-file SHA-256 checksums (\texttt{receipt.json}).
\item \textbf{Companion result page:} \url{https://mathdiscoveries.org/results/grunbaum-affine-diameters-conjecture}
\end{itemize}
\end{sloppypar}

\begin{table}[htbp]\papertablefit{2}
\centering
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}
\label{tab:verif}\label{tab:trust-ledger}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
Proposition~\ref{prop:minkowski-center}: Existence of a Minkowski center & Lean Kernel & \texttt{Grunbaum\allowbreak{}Affine\allowbreak{}Diameters\allowbreak{}Conjecture.\allowbreak{}exists\_\allowbreak{}minkowski\allowbreak{}Center} \\
Theorem~\ref{thm:theoremA}: Four affine diameters at every Minkowski center & Lean Kernel & \texttt{Grunbaum\allowbreak{}Affine\allowbreak{}Diameters\allowbreak{}Conjecture.\allowbreak{}theorem\allowbreak{}A} \\
Corollary~\ref{cor:grunbaum3}: Gr\"{u}nbaum's conjecture in dimension three & Lean Kernel & \texttt{Grunbaum\allowbreak{}Affine\allowbreak{}Diameters\allowbreak{}Conjecture.\allowbreak{}grunbaum\allowbreak{}Conjecture3} \\
Theorem~\ref{thm:theoremB-local}: Five affine diameters near every Minkowski center & Lean Kernel & \texttt{Grunbaum\allowbreak{}Affine\allowbreak{}Diameters\allowbreak{}Conjecture.\allowbreak{}theorem\allowbreak{}B\_\allowbreak{}local} \\
Theorem~\ref{thm:theoremB}: Global five-diameter bound & Lean Kernel & \texttt{Grunbaum\allowbreak{}Affine\allowbreak{}Diameters\allowbreak{}Conjecture.\allowbreak{}theorem\allowbreak{}B} \\
Corollary~\ref{cor:grunbaum4}: Gr\"{u}nbaum's conjecture in dimension four & Lean Kernel & \texttt{Grunbaum\allowbreak{}Affine\allowbreak{}Diameters\allowbreak{}Conjecture.\allowbreak{}grunbaum\allowbreak{}Conjecture4} \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier

\section{Prior work and scope}\label{sec:scope}

\paragraph{Multiplicity.}
Soltan and Nguy\^{e}n~\cite{soltan1988} give either a continuum of points on at least three diameters each or a point on a continuum of diameters~\cite{soltan2005} (Result~6.3). Step~5 extends their persistence of finitely many maximizing rays to the intervening pass. For strictly convex bodies Karasev~\cite{karasev2011} (Theorems~1.2, 2.4 and Remark~1.3) obtains $\kappa(d)$ diameters via multiplicities of maps $\mathbb R P^d\to S^d$. His estimates give $\kappa(d)\ge d/2+1$ for $d=2^\ell-2$, and only the lower bound two for $d=3,4$.

For a polytope $P$ in general relative position with $-P$, B\'{a}r\'{a}ny, Hug and Schneider~\cite{barany2016} (Theorem~1.1) show that the mean count lies in $(d,2^d-1]$, with the upper endpoint attained precisely by simplices. Otherwise the count is infinite on a set of positive volume (Introduction). Either case gives Gr\"{u}nbaum's bound. For $d\ge3$ Soltan~\cite{soltan2005} (p.~56) also reports a continuum of points on at least five diameters for polytopes, citing Nguy\^{e}n's 1990 thesis, which we have not read.

\paragraph{Parity.}
Martini and Soltan~\cite{martini2003} (Theorem~1) exclude even counts almost everywhere in a polytope if the count is finite everywhere. For $C^2$ bodies of positive Gaussian curvature, Makeev~\cite{makeev2001} (Theorem~1.1(1)) states finite oddness almost everywhere. His proof using the tautological line bundle and Sard's theorem treats the plane. Oddness alone permits three. Makeev~\cite{makeev2003} also obtains three concurrent box-contact diameters for smooth bodies in dimension three (Theorem~2), and coverage of a topological ball by chords of a fixed-point-free boundary involution (Theorem~3). Here the four local inverses give a count without smoothness or unique supports.

\paragraph{Limits.}
Neither core bound for general bodies was found in the searches logged across arXiv, zbMATH Open, Google Scholar, CORE, OEIS, Stack Exchange, Zenodo, DataCite and public code. Print books, restricted texts including~\cite{grunbaum1963,klee1953,soltan1988,guo2018} and the thesis, and rate-limited sources were outside full-text coverage. As far as these searches show, the general question remains open for $d\ge5$. In dimension five the target is six. Soltan's Problem~6.4~\cite{soltan2005} asks for a continuum of points on at least $2d-1$ diameters or one point on a continuum. Even in dimension three our neighborhood conclusion allows $q=p$ and supplies no such continuum.

\section*{Data Availability and Use of AI}

{\raggedright The two core theorems and four supporting results in Section~1 account for all six compared statements in \texttt{Challenge.lean}. All six are proved unconditionally in Lean~4.35.0 with Mathlib, using only \texttt{propext}, \texttt{Classical.\allowbreak{}choice} and \texttt{Quot.sound}. The 13 Lean files use no \texttt{native\_\allowbreak{}decide}, external hypotheses or \texttt{sorry} outside the specification stubs. The 28 explicit queries cover the six statements and 22 sanity declarations (six satisfiability witnesses, ten affirmative and six negative tests). The broader axiom check covers 298 declarations. Its displayed 287 exclude the five separately counted equations (three \texttt{eq\_1} and two \texttt{congr\_simp}) and six internal helpers. The bound of Remark~\ref{rem:step2}, for $r>1$ and finitely many maximizing directions, is also proved in Lean, as the internal lemma \texttt{minkowski\penalty5000{}Center\_\allowbreak{}max\_\allowbreak{}card\_\allowbreak{}ge}, which is not one of the six compared statements. The equality for simplices stated there and Remark~\ref{rem:dimension} are proved only in the text. The editions of this paper are at \url{https://mathdiscoveries.org/results/grunbaum-affine-diameters-conjecture}, the Lean package at \url{https://github.com/mathdiscoveries/grunbaum-affine-diameters-conjecture}. The script \texttt{compute.py} ran the rational checks of Section~\ref{sec:witnesses}. AI systems generated and checked the results, proofs and formalizations. No human mathematician has yet refereed the proof.\par}

\end{document}